\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Helmholtz Nodal Sets on Superellipses},
 pdfsubject={Nodal sets and the Dirichlet problem},pdfkeywords={Helmholtz equation, superellipse, analytic continuation, uniqueness, Lean},pdflang={en},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\rootURL}{https://github.com/CARL-JOSEPH-LEE/helmholtz-superellipses}
\newcommand{\proofCommit}{078a406a1e8e811e42aadf3f80ef55d00e139c14}
\newcommand{\revURL}{\rootURL/blob/\proofCommit}
\newcommand{\gb}[2]{\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/9aa24090f25a942595c348ce2e89bc0fcfacd24a/lean/Conjectures/PaperProblems/HelmholtzSuperellipse.lean\#L#1}{#2}}
\newcommand{\csq}[2]{\href{\revURL/Paper/Consequences.lean\#L#1}{#2}}
\newcommand{\smp}[2]{\href{\revURL/Paper/Sampling.lean\#L#1}{#2}}
\newcommand{\aq}{https://bpb-us-e1.wpmucdn.com/sites.tufts.edu/dist/e/6333/files/2021/01/proc.pdf}
\newcommand{\kp}{https://arxiv.org/pdf/2612.30792v1}

\begin{document}
\pdfbookmark[0]{Helmholtz Nodal Sets on Superellipses}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{18}{22}\selectfont Helmholtz Nodal Sets on Superellipses\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Can a nonzero solution of the Helmholtz equation on the whole plane vanish along \(x^4+y^4=1\)? We settle the superellipse case of a question of Agranovsky and Quinto. For every even \(n\ge4\) and \(a,b>0\), a nonzero global solution at positive frequency has only finitely many zeros on \(ax^n+by^n=1\), with no growth assumption. The key observation is that multiplying both coordinates by \(i\) preserves the complex quartic but reverses the sign of the spectral parameter. In higher even degrees a root of unity moves the parameter into the left half-plane. We also give a finite sampling consequence for plane waves. The {\hypersetup{urlcolor=black}\gb{1219-L1230}{main theorem}} and the sampling result are formalized in Lean~4.
\end{abstract}
\tableofcontents

\section{The question of Agranovsky and Quinto}\label{intro}
An ellipse can lie in the nodal set of a nonzero Helmholtz solution defined on the whole plane. In their 1996 study of spherical means, Agranovsky and Quinto\first{1} asked what happens when one replaces the squares in the equation of the ellipse by higher even powers. They singled out the quartic in the \href{\aq\#page=20}{question following Proposition~11.1}.

For \(a,b>0\) and \(n\) a positive even integer, write
\[
 P(x,y)=ax^n+by^n,\qquad \Gamma=\{P=1\},\qquad \Omega=\{P<1\}
\]
in the real plane. We write \(k=\lambda^2\) for the square of the frequency.
\begin{theorem}\label{main}
Let \(n\ge4\) be even and \(k>0\). If \(u\in C^\infty(\R^2,\R)\) satisfies
\begin{equation}\label{eq}
 \Delta u+ku=0\qquad\text{on }\R^2
\end{equation}
and vanishes at infinitely many points of \(\Gamma\), then \(u\equiv0\).
\end{theorem}

\newpage
\noindent
Thus no Dirichlet eigenfunction of \(\Omega\) extends to a solution of the same equation on the whole plane. Such an extension would vanish, for instance, at all points
\[
 \bigl(a^{-1/n}t,\ b^{-1/n}(1-t^n)^{1/n}\bigr),\qquad 0<t<1,
\]
whose first coordinates are distinct. Conversely, a nonzero global solution vanishing on \(\Gamma\) would restrict to a nonzero eigenfunction by analyticity. Since \(\Gamma\) is a compact connected real analytic curve, infinitely many zeros already force the entire trace to vanish. The question is whether this can happen at even one frequency.

\Hd{Spherical means.}At a zero of a global Helmholtz solution, the mean over every circle centered there vanishes. Agranovsky and Quinto credit this observation to Zalcman.\refn{1} Theorem~\ref{main} rules out this source of noninjectivity for centers on \(\Gamma\). The general injectivity problem is a separate question. Proposition~11.2 of the same paper, attributed there to unpublished notes of Agranovsky and Shapiro, concerns solutions whose distributional Fourier transform is a measure. Our proof uses no Fourier representation.

\Hd{Extension of eigenfunctions.}Khavinson, Polterovich, Saucedo and Tikhonov\first{2} ask in \href{\kp\#page=1}{Conjecture~1.1} whether global extendibility of \emph{all} Dirichlet eigenfunctions characterizes ellipses among bounded simply connected plane domains with real analytic boundary. For each of the domains considered here we can exclude even \emph{one} such eigenfunction.

By their \href{\kp\#page=5}{Theorem~1.12}, one can approximate such a domain arbitrarily closely in an analytic boundary norm by domains on which no Dirichlet eigenfunction extends globally. This leaves the original domain undecided. The obstruction in their \href{\kp\#page=19}{Lemma~6.3} uses two branches of the complexified boundary meeting with different slope moduli. Here the complex curve \(P=1\) is smooth, since both partial derivatives vanish simultaneously only at the origin. Its symmetry supplies a different obstruction.

\section{Changing the spectral parameter}\label{sign}
For the quartic, the substitution \((x,y)\mapsto(ix,iy)\) preserves \(P=1\). To exploit this symmetry we must continue both the equation and the zero boundary values. We prove the two lemmas below in Sections~\ref{extension} and~\ref{charts}, respectively.

\begin{lemma}[Entire extension]\label{ext}
Every smooth real solution of \eqref{eq} with \(k>0\) extends to an entire function \(F\) on \(\C^2\) satisfying \(F_{11}+F_{22}=-kF\), where the subscripts denote complex partial derivatives.
\end{lemma}

\begin{lemma}[Continuation on the oval]\label{rot}
Let \(n\ge2\) be even. If an entire function \(F\) on \(\C^2\) vanishes at infinitely many points of \(\Gamma\), then
\[
 F(\mu x,\nu y)=0
 \quad\text{for every }(x,y)\in\Gamma\text{ and every }\mu^n=\nu^n=1.
\]
\end{lemma}

\newpage
\begin{proof}[Proof of Theorem~\ref{main}]
Choose \(\omega^n=1\) with \(\re(\omega^2)<0\). Indeed, for \(\zeta=e^{2\pi i/n}\) we have \(\zeta^2\ne1\), so \(\sum_{j=0}^{n-1}\zeta^{2j}=0\). The term \(j=0\) has positive real part, hence some term has negative real part. For \(n=4\) we can take \(\omega=i\).

Apply Lemmas~\ref{ext} and~\ref{rot} and set \(V(x,y)=F(\omega x,\omega y)\) on the real plane. The chain rule and the continued boundary condition give
\[
 \Delta V=-k\omega^2V\quad\text{in }\Omega,\qquad V|_{\Gamma}=0.
\]
Although \(V\) can be complex valued, the real function \(|V|^2\) satisfies
\begin{equation}\label{max}
 \Delta |V|^2=2\bigl(|V_x|^2+|V_y|^2\bigr)
                  -2k\re(\omega^2)|V|^2.
\end{equation}
The right side is strictly positive wherever \(V\ne0\). A positive maximum on the compact set \(\{P\le1\}\) would occur in the interior, where both second coordinate derivatives of \(|V|^2\) would be nonpositive. Thus \(V=0\) on \(\Omega\).

This open set contains a product of real intervals. Applying the one-variable identity theorem in each variable in turn gives \(F(\omega z,\omega w)=0\) on \(\C^2\). Multiplication by \(\omega\) is invertible, so \(F=0\).
\end{proof}

For \(n=2\) both available multipliers have square \(1\). The spectral parameter stays fixed, and the maximum argument gives no contradiction.

\section{Continuing the boundary data}\label{charts}
For general continuation from real points of an irreducible complex variety, see Rigat and Wielonsky.\first{3} Here two charts suffice to reach every required phase.
\begin{proof}[Proof of Lemma~\ref{rot}]
Replace \(F(z,w)\) by \(G(z,w)=F(a^{-1/n}z,b^{-1/n}w)\). This normalizes the curve to \(x^n+y^n=1\). We use this scaling only for continuation, since it need not preserve the Laplacian. On the open unit disk define
\[
 q(t)=\exp\bigl(n^{-1}\log(1-t^n)\bigr).
\]
Since \(\re(1-t^n)>0\), the branch of the logarithm real on the positive axis makes \(q\) holomorphic, with \(q(t)>0\) for \(-1<t<1\). We have \(q(\mu t)=q(t)\) if \(\mu^n=1\), and \(q(q(t))=t\) for real \(0<t<1\).

At every real point of the normalized oval at least one coordinate has modulus at most \(2^{-1/n}<1\). After interchanging axes if necessary, infinitely many distinct zeros therefore have the form \((t,\epsilon q(t))\), with a fixed sign \(\epsilon\) and \(|t|\le2^{-1/n}\). The parameters accumulate inside the disk. Hence
\[
 G(t,\epsilon q(t))=0\qquad (|t|<1).
\]
For any \(\mu^n=1\), substitute \(\mu q(s)\) for \(t\), with \(0<s<1\). This gives \(G(\mu q(s),\epsilon s)=0\). Since \(q(\epsilon s)=q(s)\), the holomorphic function \(z\mapsto G(\mu q(z),z)\) vanishes on the interval of points \(\epsilon s\). It vanishes on the disk.

In particular, for \(|y|<1\) and \(\nu^n=1\) we may put \(z=\nu y\). Since \(q(y)=|x|\) on the real oval and \(-1\) is an \(n\)-th root of unity, we obtain \(G(\mu x,\nu y)=0\) for all the required phases. Continuity covers \(y=\pm1\). Undoing the change of coordinates proves the lemma.
\end{proof}

\newpage
\section{A direct proof of entire extension}\label{extension}
Khavinson et al.\refn{2} prove Lemma~\ref{ext} in their Lemma~6.1 by applying Aronszajn's extension theorem\first{4} to the harmonic lift \(e^{\sqrt{k}t}u(x,y)\) on \(\R^3\). We give the direct estimates used in the formal proof. They allow the size of \(u\) on large balls to grow arbitrarily fast.

\begin{lemma}\label{grad}
Suppose \(u\in C^\infty(\R^2,\R)\) satisfies \eqref{eq} with \(k>0\), \(r>0\), \(kr^2\le1\), and \(|u|\le M\) on the closed ball with center \(c\) and radius \(r\). For \(|v|\le1\),
\[
 |D_vu(c)|\le 20 M/r.
\]
\end{lemma}
\begin{proof}
Put \(g=D_vu\), \(B=r^2-|x-c|^2\), and \(E=(Bg)^2+40r^2u^2\). Since \(g\) also solves \eqref{eq}, completing a square in each coordinate gives
\[
 \Delta (Bg)^2=2|B\nabla g+2g\nabla B|^2
  -\bigl(24|x-c|^2+8B+2kB^2\bigr)g^2.
\]
Indeed \(\Delta B=-4\) and \(|\nabla B|^2=4|x-c|^2\). At an interior maximum of \(E\), use \(\Delta E\le0\) and \(|\nabla u|^2\ge g^2\) to get
\[
 80r^2g^2\le80kr^2u^2+\bigl(24|x-c|^2+8B+2kB^2\bigr)g^2.
\]
The parenthesis is at most \(24r^2\) because \(0\le kB\le1\). Thus \(r^2g^2\le 2u^2\) there, so \(E\le42r^2M^2\). At a boundary maximum \(B=0\) gives the same bound. Now \(r^4g(c)^2\le E(c)\le42r^2M^2\), which suffices.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{ext}]
Fix \(R>0\), let \(C\) bound \(|u|\) on the ball of radius \(81R\) about zero, and put \(A=80R(k+1)\). For an integer \(m\ge1\), set \(r=80R/(m+A)\). Then \(mr\le80R\) and \(r\le1/(k+1)\), so \(kr^2\le1\). For \(|x|\le R\), start with the ball of radius \(mr\) about \(x\). At each step take a directional derivative in any unit direction and shrink the radius by \(r\). Lemma~\ref{grad} costs a factor \(20/r\) on the smaller ball, since every derivative still solves \eqref{eq}. In operator norm this gives
\[
 \|D^m u(x)\|\le C\left(\frac{m+A}{4R}\right)^m
 \le Ce^A\,m!\,R^{-m},
\]
using \((m+A)^m/m!\le e^{m+A}\) and \(e<4\).

For \(|x|<R\) the Taylor remainder along the segment from \(0\) to \(x\) after degree \(m\) is bounded by \(Ce^A(|x|/R)^{m+1}\). Thus the Taylor series gives \(u\) on the real plane. Extend each multilinear coefficient complex linearly in every slot. At \(\max(|z|,|w|)\le s\) the term of degree \(m\) is bounded by \(Ce^A(2s/R)^m\), by expansion in the two coordinate vectors. Choosing \(R>2s\) gives locally uniform convergence on \(\C^2\). The resulting entire function \(F\) satisfies \(F_{11}+F_{22}+kF=0\) on the real plane by real differentiation, hence everywhere by the identity theorem applied successively in the two variables.
\end{proof}

\newpage
\section{Sampling plane waves}\label{sample}
Once the wave vectors are fixed, the theorem allows us to choose as many measurements as there are real coefficients, even if all available points cluster near one point of the oval.

\begin{corollary}\label{interpolate}
Let \(\Gamma\) and \(k\) be as in Theorem~\ref{main}. Let \(\xi_1,\ldots,\xi_m\in\R^2\) be pairwise nonparallel with \(|\xi_j|^2=k\). From any infinite set \(S\subset\Gamma\) one can choose \(2m\) distinct points at which arbitrary real values are interpolated by a unique coefficient vector in
\[
 u(p)=\sum_{j=1}^m\bigl(A_j\cos(\xi_j\cdot p)+B_j\sin(\xi_j\cdot p)\bigr).
\]
\end{corollary}
\begin{proof}
If \(u\) vanishes on \(S\), then \(u=0\) by Theorem~\ref{main}, since each summand solves \eqref{eq}. To isolate mode \(i\), choose for each \(j\ne i\) a nonzero \(v_j\) perpendicular to \(\xi_j\) and apply
\[
 T_i=\prod_{j\ne i}D_{v_j}
\]
to \(u=0\), with the empty product interpreted as the identity. These derivatives commute, and \(D_{v_j}\) kills the \(j\)-th summand. On the \(i\)-th coefficient pair, differentiation in direction \(v\) acts by
\[
 (A,B)\longmapsto(\xi_i\cdot v)(B,-A),
\]
which is invertible for \(v=v_j\) by nonparallelism. Write \(A',B'\) for the transformed pair. Then
\[
 0=(T_i u)(0)=A',\qquad 0=(D_{\xi_i}T_i u)(0)=kB'.
\]
Thus \(A_i=B_i=0\) for every \(i\).

The point evaluations on \(S\) therefore have trivial common kernel on \(\R^{2m}\). They span the dual, so we can select \(2m\) of them as a basis. The corresponding evaluation matrix is invertible.
\end{proof}
The points depend on the wave vectors and on \(S\). The argument gives no bound on the condition number of the matrix.

\Hd{Comparison with ellipses.}For a finite family of plane waves, sampling also works on an ellipse. Scale the ellipse to a circle. The \(2m\) frequencies obtained from \(\pm\xi_j\) by the transpose of the inverse scaling remain distinct. If the resulting trigonometric polynomial vanishes at infinitely many points of the circle, it vanishes on the circle by analyticity. By Theorem~5 of Kolountzakis and Papadimitrakis\first{5} it then vanishes on the plane. Undoing the scaling, we can recover the coefficients and select a basis exactly as above. For an extension to polynomial coefficients see Kolountzakis and Spyridakis.\first{6}

The distinction lies in the full space of solutions. At a Dirichlet eigenfrequency of the ellipse, a nonzero global Helmholtz solution can vanish on the entire ellipse.\refn{2}

\newpage
\section{Formalization}\label{lean}
The \gb{1219-L1230}{original proof} uses \(\C\) as a real normed space for the physical plane, with \(1,i\) as the two coordinate directions. The extension has domain \(\C\times\C\), with independent complex coordinates. The following links point to the corresponding Lean declarations.

\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}p{.32\linewidth}p{.63\linewidth}@{}}
\hline
Result & Formal proof \\ \hline
Theorem~\ref{main} & \gb{1211-L1215}{Rigidity} and \csq{32-L37}{finite intersection} \\
Dirichlet data & \csq{12-L29}{Infinitely many points}, \csq{40-L45}{vanishing}, \csq{48-L52}{quartic case} \\
Lemma~\ref{ext} & \gb{79-L158}{Derivative bounds}, \gb{347-L373}{Taylor series}, \gb{261-L287}{complexification}, \gb{383-L395}{extension}, \gb{733-L755}{equation on rotated planes}, \href{\revURL/Paper/Extension.lean\#L40-L67}{equation on \(\C^2\)} \\
Lemma~\ref{rot} & \gb{485-L535}{Change of chart}, \gb{574-L598}{infinite trace}, \gb{627-L664}{independent phases} \\
Proof of Theorem~\ref{main} & \gb{821-L837}{Root of unity}, \gb{797-L813}{positivity in \eqref{max}}, \gb{868-L907}{maximum and compactness}, \gb{936-L949}{uniqueness}, \gb{959-L999}{conclusion} \\
Lemma~\ref{grad} & \gb{1053-L1099}{Second derivative at a maximum}, \gb{1123-L1132}{square completion}, \gb{1134-L1162}{interior estimate}, \gb{1165-L1203}{gradient bound} \\
Corollary~\ref{interpolate} & \smp{67-L74}{Plane waves}, \smp{79-L117}{coefficient recovery}, \smp{121-L153}{basis selection}, \smp{181-L195}{interpolation}, \smp{206-L219}{application} \\ \hline
\end{tabular}
\end{center}

The \href{\rootURL/tree/\proofCommit}{companion repository} fixes Lean~4.36.0 and Mathlib \href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e}}. The \href{\revURL/Audit.lean\#L6-L50}{axiom audit} reports only propositional extensionality, classical choice and quotient soundness.

\Hd{Acknowledgments.}I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for hosting and verifying the proof, and the developers and contributors of Lean and Mathlib for the infrastructure used in the formalization.

\Hd{Use of AI.}OpenAI Codex was used extensively in finding the argument, formalizing the proofs, searching the literature, and drafting and revising this manuscript.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{2pt}
\bibitem{r1}\hypertarget{ref1}{}M.~L. Agranovsky and E.~T. Quinto,
\href{\aq\#page=20}{Injectivity of the spherical mean operator and related problems},
in \emph{Complex Analysis, Harmonic Analysis and Applications} (Bordeaux, 1995), Pitman Res. Notes Math. Ser. \textbf{347}, Longman, Harlow, 1996, 12--36. See \S11, especially the question between Propositions~11.1 and~11.2.
\bibitem{r2}\hypertarget{ref2}{}D. Khavinson, I. Polterovich, M. Saucedo and S. Tikhonov,
\href{https://arxiv.org/abs/2612.30792v1}{Steklov eigenfunctions with entire extensions}, arXiv:2612.30792v1 (2026), Conjecture~1.1, Theorem~1.12 and Lemmas~6.1, 6.3.
\bibitem{r3}\hypertarget{ref3}{}S. Rigat and F. Wielonsky, \href{https://arxiv.org/pdf/2304.02318v1\#page=5}{Boundary value problems and Heisenberg uniqueness pairs}, arXiv:2304.02318v1 (2023), Proposition~2.2.
\bibitem{r4}\hypertarget{ref4}{}N. Aronszajn,
\href{https://www.numdam.org/item/SEDP_1975-1976____A26_0.pdf\#page=26}{General Cauchy formulas in \(\C^n\)}, S\'eminaire Goulaouic--Schwartz (1975--1976), Exp. XXV, 1--28, \S5.
\bibitem{r5}\hypertarget{ref5}{}M.~N. Kolountzakis and M. Papadimitrakis,
\href{https://arxiv.org/pdf/1604.06454v2\#page=5}{Measurable Steinhaus sets do not exist for finite sets or the integers in the plane}, Bull. Lond. Math. Soc. \textbf{49} (2017), 798--805, Theorem~5.
\bibitem{r6}\hypertarget{ref6}{}M.~N. Kolountzakis and E. Spyridakis,
\href{https://arxiv.org/pdf/2404.03405v1\#page=6}{Curves in the Fourier zeros of polytopal regions and the Pompeiu problem}, \href{https://doi.org/10.1007/s10476-024-00054-5}{Anal. Math. \textbf{50} (2024), 1081--1098}, Theorem~2.1 in the preprint.
\end{thebibliography}
\end{document}